\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=27mm,top=27mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage{enumitem,fancyhdr,xcolor}
\definecolor{ink}{HTML}{164C64}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Finite threshold experiments for one- and two-level forecast classification},pdfauthor={Etsuo Kato}}
\setlist[enumerate]{leftmargin=1.75em,itemsep=2pt,topsep=4pt}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\title{\LARGE\bfseries Finite threshold experiments for\\one- and two-level forecast classification}
\author{Etsuo Kato}
\date{3 January 2027}
\begin{document}
\maketitle
\begin{abstract}
A connected family of laws on the line invariant under positive affine transformations is a single location-scale orbit if its distribution functions are continuous and strictly increasing and two cuts identify the law locally. On a smooth orbit, infinitesimal consistency for all thresholds at a state is equivalent to passing every list consisting of two fixed first-level cuts and at most three further queries. Each list may use its own sequence of signals. A common sequence with at most three outcomes then exists. Five queries per list are necessary in general even at one level. We construct a smooth perturbation of the Cauchy density that passes every four-query list at every state but fails a five-query list. If the first-level density is known to be Gaussian or full-line Pearson IV or VII, joint infinitesimal consistency at a given state is equivalent to passing every list consisting of two fixed first-level cuts, one further first-level query and one second-level query. The tests use shrinking signals and varying thresholds. Consistent rational-cut tables with local two-sided bounds recover laws and their weak topology, leaving the structural hypotheses separate.



\end{abstract}

\section{Reports and recovery of a state space}\label{sec:1}

A cut at $t$ reports the probability of $(-\infty,t]$. Two distinct cuts give a three-cell histogram with two free entries. We ask when those entries determine a state and how many probabilities must be preserved together when a signal changes that state.

Foster and Stine \cite{FosterStine} study the evolution of forecast probabilities at a fixed threshold as a martingale. Here the signal may depend on the entire list of thresholds. The orbit question also differs from the characterization by S. Kato and McCullagh \cite{KatoMcCullagh}, who compare two transformation-group orbits on complex space. We use local identification to count the orbits of a single group on laws on the line.

The classification in \cite{KatoBayesian} assumes quartile identification and a common update for all thresholds. Its Lemma 3.1 uses two independent threshold gradients, and Proposition 5.2 constructs a three-point Cauchy update. We derive quartile identification from local reports, reduce the common-update condition to separate tests with two prescribed cuts and rational free thresholds, and establish the sharp list size at one level. Section~\ref{sec:5} uses the one-level classification, which can be tested at a single state. Once the density is known to be Gaussian or full-line Pearson IV or VII, we can test joint consistency at each state by keeping the same two anchors and varying just one additional query at each level (Proposition~\ref{res:7} and Corollary~\ref{res:8}).

\newpage
\begin{theorem}[orbit recovery]\label{res:1}
Let $\mathcal M$ be a nonempty connected family of probabilities on $\mathbb R$ with continuous strictly increasing distribution functions, equipped with the weak topology and invariant under all maps $x\mapsto a+bx$, $b>0$. At each $P\in\mathcal M$ assume that some two-cut report is injective on a relative neighborhood of $P$. Then $\mathcal M$ is a single location-scale orbit. Conversely, a single such orbit is connected and every pair of distinct cuts identifies it globally.
\end{theorem}

\begin{proof}
For the continuous strictly increasing distribution function $\Phi_P$ of $P$ and $t_1<t_2$, the report on its orbit is
\[
(a,b)\longmapsto (\Phi_P((t_1-a)/b),\Phi_P((t_2-a)/b)).
\]
This is a homeomorphism onto the open triangle $0<p_1<p_2<1$: take $h_i=\Phi_P^{-1}(p_i)$, $b=(t_2-t_1)/(h_2-h_1)$ and $a=t_1-bh_1$. Choose a relatively open neighborhood $U$ where the report is injective. A small open parameter neighborhood of $(0,1)$ maps into $U$ by weak continuity. Its reports contain an open neighborhood $V$ of the original report. Every member of $U$ reporting in $V$ coincides with an orbit member by injectivity. Cut probabilities are continuous on this atomless family. Thus every orbit is open and the partition into orbits is trivial by connectedness. The converse follows from the same formulas.
\end{proof}

In fact, with the full group action, any two different orbits have the same image for any fixed pair of cuts, namely the open three-cell simplex. The local property is what permits the transition from reports to states. A single continuous scalar report cannot be locally injective on the orbit: a small circle in parameter space would embed in the line.

The number two restricts the local dimension of the family. More generally, any continuous report into $\mathbb R^2$ that is injective on a neighborhood of each point suffices. The two-cut inverse above already shows that the orbit parametrization is injective. On a small open parameter neighborhood the orbit map followed by the report is continuous and injective, so invariance of domain gives the open image needed above.

\begin{proposition}[consistent finite tables]\label{res:2}
For each state suppose one has a probability vector for every finite partition by rational cuts. Write $\Phi_P(v)$ for the one-cut value at $v$ for a state labeled $P$. Assume compatibility under merging adjacent cells, one-cut values tending to zero and one at the two ends, and local bounds
\[
c_K(v-u)\le \Phi_P(v)-\Phi_P(u)\le C_K(v-u)
\]
for rational $u<v$ in each compact interval $K$, with $0<c_K\le C_K<\infty$ allowed to depend on the state. Then each state modulo equality of reports defines a unique atomless full-support law. The topology of coordinatewise report convergence on these laws is the weak topology.
\end{proposition}

\begin{proof}
Merging reduces every vector to differences of one-cut entries and the two tails. The bounds give a unique continuous strictly increasing extension with the stated limits. It defines the law. Rational cuts squeeze every real cut at a continuous limit, giving the topology assertion by the distribution function criterion. Both topologies are metrizable since the report coordinates are countable and the weak topology on laws on the line is metrizable.
\end{proof}

To invoke the smooth classification below we additionally require that the extensions have strictly positive $C^1$ densities. The table conditions alone imply none of connectedness, affine invariance, local identification or the stated smoothness. Two distinct Gaussian laws already give a disconnected example without affine invariance, and a Laplace law lacks a $C^1$ density. To see the identification issue, all finite Gaussian mixtures with positive weights and variances have compatible tables and form a connected affine-invariant family containing distinct orbits.

\newpage
\section{Reduction to five-query lists}\label{sec:2}

Let $m$ and $s$ be the midpoint and half-gap of the first and third quartiles. Write $z=(m,s)\in\mathbb H=\mathbb R\times(0,\infty)$ and $H_t(z)=G((t-m)/s)$, where $G(-1)=1/4$, $G(1)=3/4$ and $p=G'$ is strictly positive and $C^1$. A $C^2$ map $F:\mathbb H\to\mathbb H$ specifies the state of the second forecast. Use either class
\[
\mathcal H_1=\{H_t:t\in\mathbb R\},\qquad
 \mathcal H_2=\mathcal H_1\cup\{H_t\circ F:t\in\mathbb R\}.
\]
A query specifies a threshold and a level. A list passes at $z$ if there are random displacements $\delta_j$ with $|\delta_j|\le r_j$ and $z+\delta_j\in\mathbb H$ almost surely, $r_j\downarrow0$ and $h_j=\mathbb E|\delta_j|^2>0$, such that for each query $g$ in the list
\[
\mathbb E g(z+\delta_j)-g(z)=o(h_j).
\]
The sequence is shared within a list and may vary between lists. For an infinite class we require the same sequence for every query, with pointwise errors.

\begin{theorem}[two anchors and three free queries]\label{res:3}
Fix a state, either class, and two distinct first-level cuts, called the anchors. The following are equivalent.

\begin{enumerate}
\item One sequence passes the entire class.
\item Every list containing the anchors and at most three further queries passes.
\item Every such list passes with at most three signal outcomes at each step.
\end{enumerate}

In 2 and 3 one may restrict the free thresholds to rational numbers. Whenever these conditions hold, the sequence in 1 can be chosen with at most three outcomes at each step.
\end{theorem}

\begin{proof}
At the given state put
\[
J(g)=(g_m,g_s,g_{mm}/2,g_{ms},g_{ss}/2).
\]
For $y=(t-m)/s$ we have $\nabla H_t=-p(y)(1,y)/s$. Thus the anchor gradients are independent. If an anchored list passes, set
\[
d_j=\mathbb E\delta_j/h_j,\qquad Q_j=\mathbb E[\delta_j\delta_j^\top]/h_j.
\]
The matrices are positive semidefinite of trace one. Taylor expansion gives
\[
d_j\cdot\nabla g+\tfrac12\operatorname{tr}(Q_jD^2g)=o(1).
\]
Indeed the remainder before division is bounded in expectation by $h_j$ times a quantity tending to zero by continuity of the Hessian. The anchor equations bound $d_j$ by invertibility of their gradient matrix. A convergent subsequence yields a pair satisfying
\begin{equation}\label{eq:1}
Q\succeq0,\quad \operatorname{tr}Q=1,\qquad
 Lg:=d\cdot\nabla g+\tfrac12\operatorname{tr}(QD^2g)=0.
\end{equation}

Under 2, extend the anchor jets to a basis of the span of all jets using at most three more queries. Rational free thresholds suffice by continuity in $t$ and closedness of every linear subspace of $\mathbb R^5$. Apply the preceding extraction to this one list. Since $Lg$ is linear in $J(g)$,~\eqref{eq:1} holds for the entire class.

For any pair in~\eqref{eq:1}, take $\xi$ uniform on the vertices of a centered equilateral triangle of circumradius $\sqrt2$. Then $\mathbb E\xi=0$ and $\mathbb E\xi\xi^\top=I$. Set
\[
\delta=\rho Q^{1/2}\xi+\rho^2 d,\qquad
 \mathbb E|\delta|^2=\rho^2+\rho^4|d|^2.
\]
Choose any sequence $\rho_j\downarrow0$ with $\rho_1$ small enough that all three updated states lie in $\mathbb H$ at every step. The expected increment is $\rho^2 Lg+o(\rho^2)$ for each fixed $g$. This gives 1 and 3 from 2. Both 1 and 3 imply 2 by restriction. The same construction works for any single passing anchored list using its own extracted pair.
\end{proof}

If $Q=vv^\top$ has rank one, the two equiprobable displacements $\pm\rho v+\rho^2d$ suffice. Pooling the numerical cuts of a list gives at most six bins per forecast. This counts observation bins separately from signal outcomes. The basis list depends on the jets at the state. The theorem gives neither a prescribed universal grid nor a decision from finitely many observations.

\textbf{A planar interpretation.} The anchor equations determine the drift $d(Q)$ linearly from $Q$. The trace-one positive semidefinite matrices form a closed disk $\Delta$ in the coordinates $(Q_{11}-1/2,Q_{12})$, since the determinant condition is $(Q_{11}-1/2)^2+Q_{12}^2\le1/4$. Each additional query $g$ defines a compact convex set
\[
K_g=\{Q\in\Delta:d(Q)\cdot\nabla g+\tfrac12\operatorname{tr}(QD^2g)=0\}.
\]
By the extraction and construction above, an anchored list passes exactly when the corresponding sets $K_g$ have a common point. If every subfamily of at most three sets intersects, the planar Helly theorem \cite[Theorem 1.1]{HellySurvey} gives intersection for every finite subfamily. Compactness of $\Delta$ then gives a point common to all queries. This explains the count of two anchors plus three free queries. Theorem~\ref{res:6} shows that even among first-level queries, pairwise intersection can coexist with an empty total intersection.

\textbf{The first-level equation.} Write $d=(d_m,d_s)$, $\ell=p'/p$ and $q(y)=Q_{11}+2Q_{12}y+Q_{22}y^2$. At $z=(m,s)$ the entries $mm,ms,ss$ of $s^2D^2H_t$ are $p'$, $yp'+p$ and $y^2p'+2yp$, evaluated at $y=(t-m)/s$. Thus $LH_t=0$ is equivalent to
\begin{equation}\label{eq:2}
\tfrac12 q(y)\ell(y)+\tfrac12q'(y)=s(d_m+d_sy).
\end{equation}
This formula also holds in any positive affine parametrization of the base variable. At $(0,1)$ the threshold $t$ equals $y$.

\section{Consequences for classification}\label{sec:3}

\begin{corollary}\label{res:4}
Under Theorem~\ref{res:1} and the density assumptions of Section~\ref{sec:2}, the following classifications hold.

\begin{enumerate}
\item The orbit passes the first-level tests of Theorem~\ref{res:3} at a single state if and only if it has, up to positive affine standardization, a Gaussian density or a full-line Pearson IV or VII density
\[
c_{\alpha,\eta}(1+y^2)^{-\alpha}\exp(\eta\arctan y),
 \qquad \alpha>1/2,\quad \eta\in\mathbb R.
\]
\item Identify $(m,s)$ with $m+is$. Suppose $F$ extends continuously to an open interval of the boundary $\mathbb R$ with real, non-affine trace. The two-level tests pass at every state if and only if the orbit is Cauchy and $F$ is holomorphic or antiholomorphic.
\end{enumerate}

In each case the classified models admit arbitrarily small nontrivial exact updates at every state when signal cardinality is unrestricted. Exactness means equality of expected and original probabilities for every required threshold.
\end{corollary}

\begin{proof}
Theorem~\ref{res:1} implies global quartile identification. In part 1, first apply Theorem~\ref{res:3} at the given state to obtain a common sequence. To transfer it from $(m,s)$ to $(m',s')$, use $\delta'_j=(s'/s)\delta_j$ and match thresholds by $t'=m'+(s'/s)(t-m)$. The probabilities agree before and after displacement and the mean square scales by $(s'/s)^2$. Thus the common identities hold everywhere. For part 2 apply Theorem~\ref{res:3} separately at each state. The one-level classification \cite[Theorem 2.2]{KatoBayesian} and the two-level characterization \cite[Theorem 2.1]{KatoBayesian} now apply in both directions, including their exact existence assertions.
\end{proof}

For a Gaussian, take $Q=\operatorname{diag}(1,0)$ and choose the drift by~\eqref{eq:2}, since $\ell$ is affine. For the quartile-standardized Cauchy law, $\ell(y)=-2y/(1+y^2)$. Writing $Q_{11}=1/2+a$, $Q_{22}=1/2-a$ and $Q_{12}=b$, equation~\eqref{eq:2} for all cuts becomes
\[
b(1-y^2)-2ay=s(d_m+d_sy)(1+y^2).
\]
The cubic and linear coefficients give $d_s=a=0$, and the constant and quadratic coefficients give $b=d_m=0$. Hence already the first level forces $Q=I/2$ and $d=0$. A two-point law has centered covariance of rank at most one, whereas along an extracted subsequence its normalized covariance $Q_j-h_jd_jd_j^\top$ would converge to $I/2$. Since the rank-at-most-one condition is closed, three outcomes are optimal for a common Cauchy signal, including in part 2 \cite[Proposition 5.2]{KatoBayesian}.

The next result excludes nontrivial finite mixtures representing a single law in its orbit. Teicher \cite{Teicher} proved identifiability for finite mixtures of univariate Gaussian laws. Yakowitz and Spragins \cite{YakowitzSpragins} established the equivalence between finite-mixture identifiability and linear independence and treated multivariate Gaussian laws. For $\eta=0$ the Pearson family is a rescaled Student family with $2\alpha-1$ degrees of freedom, covered by Holzmann, Munk and Gneiting \cite{HolzmannEtAl}. The local Cauchy case also follows from \cite[Proposition 5.1]{KatoBayesian}. We include a direct argument covering the asymmetric case $\eta\ne0$ as well.

\begin{proposition}[exact finite signals]\label{res:5}
In every orbit in Corollary~\ref{res:4}, a finitely supported signal preserving all first-level probabilities exactly is concentrated at the original state.
\end{proposition}

\begin{proof}
Equality at every cut implies equality of continuous densities. Use the canonical location-scale parameters of each displayed family, which are in bijection with quartile parameters. After combining repeated states and subtracting the original density, it suffices to exclude a nonzero linear relation among distinct densities.

For Gaussians take moment generating functions with argument $\tau$. Among terms with nonzero coefficients choose the largest variance and then the largest mean at that variance. Divide by its exponential $\exp(m\tau+s^2\tau^2/2)$ and let $\tau\to+\infty$. Only its coefficient survives.

For fixed $\alpha,\eta$, the Pearson density in the variable $y=(x-m)/s$ is proportional to
\[
(1+iy)^{-\alpha-i\eta/2}(1-iy)^{-\alpha+i\eta/2}
\]
with branches chosen at $y=0$. The germs along the real line continue along any path avoiding the finitely many points $m\pm is$ of the relation. Continue along a path whose final part is a straight segment ending at one upper point $m+is$ in a disk containing no other such point. Its term has modulus asymptotic to a positive constant times $|x-(m+is)|^{-\alpha}$, while all other continued terms remain bounded. The continued relation forces its coefficient to vanish. This applies to every term.
\end{proof}

\section{Sharpness of the five-query bound}\label{sec:4}

\begin{theorem}\label{res:6}
There is a strictly positive smooth density outside both families of Corollary~\ref{res:4} for which every list of at most four first-level queries passes at every state with at most three outcomes. At every state some list of five first-level queries fails.
\end{theorem}

\begin{proof}
Work first in arbitrary location-scale coordinates at $(0,1)$, where $s=1$ in~\eqref{eq:2}. We use trace two for convenience, dividing both $Q$ and $d$ by two before applying~\eqref{eq:1}.

Fix a nonzero real $w\in C_c^\infty(\mathbb R)$ and let
\[
p_\varepsilon(y)=\frac{C_\varepsilon}{1+y^2}
 \exp\!\left(\varepsilon\int_{-\infty}^y w(r)\,dr\right).
\]
The exponential is bounded above and below by positive constants, so normalization is possible. For $\varepsilon>0$ the logarithmic derivative $-2y/(1+y^2)+\varepsilon w(y)$ agrees with a rational function on a tail but differs elsewhere. It cannot be rational, whereas every positive affine image of either family has rational logarithmic derivative.

Put $Q_{11}=1+a$, $Q_{22}=1-a$, $Q_{12}=b$, and write $q_{a,b}$ for $q$. Multiplying~\eqref{eq:2} by $1+y^2$ gives
\begin{equation}\label{eq:3}
\underbrace{b(1-y^2)-2ay-(d_m+d_sy)(1+y^2)}_{T(a,b,d_m,d_s)(y)}
 =-\tfrac{\varepsilon}{2}(1+y^2)w(y)q_{a,b}(y).
\end{equation}
The map $T$ is a linear isomorphism onto the polynomials of degree at most three, by comparison of coefficients.

\textbf{Uniform interpolation bound.} For four distinct real nodes $Y$, let $I_Y f$ be the cubic interpolant (degree at most three). For $f\in C^3$ supported in $[-R,R]$, $R\ge1$, the coefficient norm of $I_Yf$ satisfies
\[
\|I_Y f\|_{\rm coeff}\le C_R\|f\|_{C^3}
\]
independently of $Y$. To prove this, split off the nodes $y_i$ with $|y_i|>R+1$ and form $B(y)=\prod_{i:\,|y_i|>R+1}(1-y/y_i)$. If no nodes remain the interpolant is zero. Otherwise let $k$ be the number remaining. On $[-R,R]$ each factor has modulus at least $1/(R+1)$, and the coefficients of $B$ are uniformly bounded. Each derivative of $1/B$ through order three is therefore uniformly bounded on $[-R,R]$. Since $f$ and its first three derivatives vanish at both endpoints, $f/B$, extended by zero outside $[-R,R]$, has $C^3$ norm bounded by a constant depending only on $R$ times $\|f\|_{C^3}$. Interpolate this quotient at the remaining $k$ nodes by a polynomial $E$ of degree at most $k-1$. In Newton form each divided difference of order $j\le k-1\le3$ is bounded by the supremum of the $j$th derivative divided by $j!$. The Newton products have bounded coefficients since the remaining nodes lie in $[-R-1,R+1]$. Thus $E$ has the required bound. The product $BE$ has degree at most $(4-k)+(k-1)=3$ and agrees with $f$ at all four nodes, so $I_Yf=BE$.

\textbf{Solving the four equations.} Write $\theta=(a,b,d_m,d_s)$ and $f_\theta=-\tfrac12(1+y^2)wq_{a,b}$. Equation~\eqref{eq:3} at the nodes is equivalent to
\[
\theta=\varepsilon T^{-1}I_Y f_\theta=\varepsilon(c_Y+A_Y \theta).
\]
The function $f_\theta$ is affine in $\theta$ with fixed smooth compactly supported coefficients. The bound just proved gives $\|c_Y\|,\|A_Y\|\le M$ in Euclidean and induced norms for one $M>0$ independent of the nodes. Choose $0<\varepsilon M<1/2$. The map is a contraction and its fixed point satisfies
\[
\sqrt{a^2+b^2}\le\|\theta\|\le\frac{\varepsilon M}{1-\varepsilon M}<1.
\]
Both eigenvalues $1\pm\sqrt{a^2+b^2}$ are positive. The construction in Theorem~\ref{res:3} now passes the four queries. Shorter lists, after removing repetitions, extend to four distinct nodes.

\textbf{A failing list.} Take four distinct nodes outside the support of $w$ and a fifth where $w\ne0$. A passing sequence would give~\eqref{eq:2} by extraction using any two cuts as anchors, followed by rescaling to trace two. The four exterior nodes force the cubic $T \theta$ to vanish identically. Thus $\theta=0$ and $q=1+y^2$, contradicting~\eqref{eq:3} at the fifth node.

The threshold change in Corollary~\ref{res:4} transfers both conclusions to every state. Finally, if the base quartiles have midpoint $\mu$ and half-gap $\sigma$, the change to quartile coordinates is $(m,s)\mapsto(m+\mu s,\sigma s)$. This invertible linear change preserves shrinking support, makes mean squares comparable, and leaves probabilities and support sizes unchanged.
\end{proof}

For any two prescribed anchors at any state, some list containing them and three further first-level queries fails. Otherwise Theorem~\ref{res:3} would yield a common sequence, contradicting the failing list above. The free cuts can even be taken rational. Taking $F$ to be the identity gives the same obstruction for unrestricted two-level tests, but its trace is affine.

\section{Four-query tests after first-level classification}\label{sec:5}

\begin{proposition}\label{res:7}
Suppose the first-level density belongs to one of the families in Corollary~\ref{res:4}, part 1. Fix a state, two first-level anchors and any $C^2$ map $F:\mathbb H\to\mathbb H$. A common sequence passes $\mathcal H_2$ at this state if and only if every list consisting of the anchors, one further first-level query and one second-level query passes. The free thresholds may be restricted to rational numbers.
\end{proposition}

\begin{proof}
Necessity follows by restriction. For sufficiency, the key point is that after the two anchor equations are imposed, the remaining first-level condition reduces to the vanishing of the factor $\beta_1 y+\beta_0$ below, which has degree at most one.

In the actual quartile coordinates write $\ell=N/D$ with $D>0$. For a Gaussian, $D=1$ and $N$ is linear with negative slope. For a Pearson density, $D$ is an irreducible quadratic and $N$ has degree one. These facts follow by differentiating the log densities in Corollary~\ref{res:4} and persist under positive affine changes of variable. By~\eqref{eq:2} the residual polynomial
\[
P_{Q,d}(y)=\tfrac12 q(y)N(y)
 +D(y)\bigl(\tfrac12 q'(y)-s(d_m+d_sy)\bigr)
\]
has degree at most three, and its zeros correspond to first-level equations.

There is at most one pair with $\operatorname{tr}Q=1$ and $P_{Q,d}\equiv0$. In the Gaussian case the cubic and quadratic coefficients successively force $Q_{22}=Q_{12}=0$. In the Pearson case $D$ divides $qN$ and is coprime to $N$, so $q$ is proportional to $D$. In either case the trace fixes $Q$, and~\eqref{eq:2} fixes $d$.

Now fix a second-level query $g$ with a rational threshold. Consider the set of pairs $(Q,d)$ with $Q\succeq0$, $\operatorname{tr}Q=1$ satisfying the two anchor equations and $Lg=0$. It is nonempty by extraction from a passing list, convex by linearity, and compact because the anchor equations determine $d$ continuously from $Q$. For the two distinct standardized anchor values $y_1,y_2$ write
\[
P_{Q,d}(y)=(y-y_1)(y-y_2)(\beta_1 y+\beta_0).
\]
The image $C_g$ of this set under $(Q,d)\mapsto(\beta_1,\beta_0)$ is compact and convex, since division by the fixed factors is linear on these polynomials.

For each $y_3=(t-m)/s$ with $t\in\mathbb Q$ and $y_3\notin\{y_1,y_2\}$, extraction from the corresponding four-query list gives a point of $C_g$ on the line $y_3\beta_1+\beta_0=0$. These lines are dense among all lines through the origin because the available values of $y_3$ are dense in $\mathbb R$. Compactness gives intersection with every limiting line by taking a convergent subsequence of intersection points. In particular $|y_3|\to\infty$ gives the line $\beta_1=0$.

Hence $(0,0)\in C_g$. Indeed, if a nearest point $v$ to the origin were nonzero, for each $c\in C_g$ the segment $v+\lambda(c-v)$, $0\le\lambda\le1$, would lie in $C_g$. Its squared distance from the origin has nonnegative right derivative at $\lambda=0$, so $v\cdot c\ge |v|^2>0$. This contradicts intersection with the line perpendicular to $v$ through the origin. Thus some pair annihilates the entire first level and $g$. By uniqueness the pair is independent of $g$. Continuity of second-level jets in the threshold extends the conclusion from rational cuts to all cuts. The construction of Theorem~\ref{res:3} gives the common sequence.
\end{proof}

\begin{corollary}[two stages of testing]\label{res:8}
Under the hypotheses of Corollary~\ref{res:4}, part 2, fix any two first-level anchors, the same at every state. The orbit is Cauchy and $F$ is holomorphic or antiholomorphic if and only if both requirements below hold.

\begin{enumerate}
\item At one state, every list of the anchors and up to three further first-level queries passes.
\item At every state, every list of the anchors, one further first-level query and one second-level query passes.
\end{enumerate}
\end{corollary}

\begin{proof}
The first requirement gives the one-level classification by Corollary~\ref{res:4}. Proposition~\ref{res:7} then turns the second requirement into common two-level consistency at every state, so Corollary~\ref{res:4} applies again. The converse follows by restricting the common sequences.
\end{proof}

\textbf{Remaining question.} Under the non-affine boundary hypothesis, can a density outside the Gaussian and Pearson classes pass every anchored list with at most two further queries of either level at every state? Proposition~\ref{res:7} rules out any other obstruction to the sufficiency of these four-query tests. Under this boundary hypothesis, Theorem~\ref{res:6} controls only the first-level lists and does not decide the question.

\section{Limits of fixed reports}\label{sec:6}

At a single state, finitely many cuts cannot identify an unrestricted density. Add a small multiple of the derivative of a nonzero smooth bump supported strictly inside one unobserved interval to a Gaussian density. Positivity persists by compactness, and every reported mass is unchanged by integration. Even the two quartile cuts may be included in the grid. Theorem~\ref{res:3} allows thresholds to vary. A separate question is which restrictions on information acquisition imply local two-cut identification. Proposition~\ref{res:2} and the mixture example show why consistency under merging alone cannot supply it.

\section*{AI use}

ChatGPT (GPT-6.3 Astra), including the use of Codex, was used for mathematical development, verification, literature checks, drafting and revision, and to prepare and check the \LaTeX{} source and PDF. Claude Opus 5.6 provided AI review, proposed the four-query counterexample and its interpolation argument, and suggested the three-outcome reduction and the exact finite-signal obstruction. Claude Opus 5.6 also proposed the conditional four-query result with separate Gaussian and Pearson proofs and suggested the connection with Helly's theorem. ChatGPT developed the unified convexity proof in Proposition~\ref{res:7} and the elementary interpolation bound in Theorem~\ref{res:6}.

\end{document}